\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\title{Exact Rational Linear Algebra, Farkas' Lemma, Linear Programming Duality, and von Neumann's Minimax Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a completely self-contained, zero-import Lean~4.37.1 formalization (\texttt{LPDualityFarkas.lean}, namespace \texttt{LPDualityFarkas}) developing the exact rational foundations of linear optimization and two-player zero-sum game theory. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) canonical reduced-fraction rational arithmetic $\mathbb{Q}$ with decidable equality and order, proving the full ordered-field axioms together with an exact absolute value; (ii) finite sums over $\mathrm{Fin}\,n$, vectors, inner products, linear combinations, matrices, transpose, block stacking and concatenation, and the fundamental adjoint identity $y^T (A x) = (y^T A) x$; (iii) Fourier--Motzkin elimination over $\mathbb{Q}$ with inductive nonnegative conic certificates and an exact equivalence between the conic hull and explicit nonnegative weight vectors, yielding a complete decision characterization of finite rational linear inequality systems; (iv) Farkas' lemma and theorems of the alternative in all three classical forms---standard equality ($Ax = b, x \ge 0$), nonnegative inequality ($Ax \le b, x \ge 0$), and sign-unrestricted inequality ($Ax \le b$)---including mutual exclusivity and exact iff statements; (v) weak duality, strong duality, primal-boundedness existence, unboundedness from dual infeasibility, and exact complementary slackness for both standard inequality-form and standard equality-form linear programs; and (vi) von Neumann's minimax theorem for finite two-player zero-sum matrix games over the rational probability simplex, proving weak minimax, value uniqueness, Nash saddle-point equilibrium existence, the maximin--minimax identity, and the vanishing value of skew-symmetric games ($A^T = -A$). All 35 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with \texttt{Q.le\_trans} using only \texttt{propext} and \texttt{Classical.choice}).
\end{abstract}


\section{Introduction}
Farkas' lemma, strong linear programming duality, and von Neumann's minimax theorem form a tightly linked trinity at the core of convex optimization, mathematical economics, and combinatorial game theory \cite{farkas1902,vonneumann1928,chvatal1983,schrijver1986,matousek2007}. Over the rationals $\mathbb{Q}$, every step from basic arithmetic to Nash saddle-point existence admits a purely algebraic, finite, and exact proof via Fourier--Motzkin elimination \cite{ziegler1995}.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{LPDualityFarkas.lean}, namespace \texttt{LPDualityFarkas}, 2{,}926 lines, 135{,}701 bytes). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 35 declarations are archived in \texttt{anc/verification.log}.

\section{Canonical Exact Rational Arithmetic}

We represent exact rational numbers as canonical reduced fractions with strictly positive denominators:
\[
\mathbb{Q} := \{ (n, d) \in \mathbb{Z} \times \mathbb{N} \mid d > 0 \;\land\; \gcd(|n|, d) = 1 \} \qquad (\texttt{Q}).
\]
Because the representation is canonical, Leibniz equality coincides with mathematical equality, giving automatic computable decidable equality (\texttt{DecidableEq Q}).

A smart constructor \texttt{mkQ n d hd} divides numerator and denominator by $g = \gcd(|n|, d) > 0$. Using exact integer division and Euclid's coprimality lemma (\texttt{Nat.Coprime.dvd\_of\_dvd\_mul\_left}), we establish the cross-multiplication characterization:
\begin{lemma}[Canonical Equality and Order]
For all $a, b \in \mathbb{Q}$ and integers $n_1, n_2$ with positive denominators $d_1, d_2$:
\begin{enumerate}
\item $a = b \iff a.\mathrm{num} \cdot b.\mathrm{den} = b.\mathrm{num} \cdot a.\mathrm{den}$ (\texttt{Q.eq\_iff\_cross}, \texttt{Q.ext\_of\_cross}).
\item $\mathrm{mkQ}(n_1, d_1) = \mathrm{mkQ}(n_2, d_2) \iff n_1 d_2 = n_2 d_1$ (\texttt{Q.mkQ\_eq\_iff}).
\item $\mathrm{mkQ}(n_1, d_1) \le \mathrm{mkQ}(n_2, d_2) \iff n_1 d_2 \le n_2 d_1$ (\texttt{Q.mkQ\_le\_iff}).
\end{enumerate}
\end{lemma}

From the reduction rules \texttt{mkQ\_add}, \texttt{mkQ\_mul}, \texttt{mkQ\_neg}, \texttt{mkQ\_zero}, and \texttt{mkQ\_self}, we prove all ordered-field axioms without quotient types: commutativity and associativity of addition and multiplication (\texttt{Q.add\_comm}, \texttt{Q.add\_assoc}, \texttt{Q.mul\_comm}, \texttt{Q.mul\_assoc}), additive and multiplicative identities and inverses (with totalized $0^{-1} = 0$, \texttt{Q.mul\_inv\_cancel}), distributivity (\texttt{Q.left\_distrib}, \texttt{Q.right\_distrib}), totality, antisymmetry, and transitivity of $\le$ (\texttt{Q.le\_total}, \texttt{Q.le\_antisymm}, \texttt{Q.le\_trans}), compatibility with addition and nonnegative multiplication (\texttt{Q.add\_le\_add\_left}, \texttt{Q.mul\_le\_mul\_of\_nonneg\_left}), positivity of inverses (\texttt{Q.inv\_pos\_of\_pos}), division-order equivalences (\texttt{Q.le\_div\_iff}, \texttt{Q.div\_le\_iff}), and the absolute value \texttt{qabs} satisfying $0 \le |a|$, $a \le |a|$, and $-a \le |a|$. Transitivity instances enable \texttt{calc} chains mixing $\le$ and $<$ directly over $\mathbb{Q}$.

\section{Finite Sums, Vectors, Linear Combinations, and Matrices}

Vectors and matrices are modeled functionally as $\mathrm{Vec}(n) := \mathrm{Fin}\,n \to \mathbb{Q}$ and $\mathrm{Mat}(m, n) := \mathrm{Fin}\,m \to \mathrm{Fin}\,n \to \mathbb{Q}$. Finite sums $\sum_{i \in \mathrm{Fin}\,n} f(i)$ (\texttt{finSum}) are defined recursively on $n$, establishing linearity, congruence, monotonicity, Kronecker delta evaluation (\texttt{finSum\_single}), index-block splitting over $\mathrm{Fin}(m + n)$ (\texttt{finSum\_add\_index}), nonnegativity vanishing ($\forall i, 0 \le f(i)$ and $\sum f = 0$ imply $\forall i, f(i) = 0$; \texttt{finSum\_eq\_zero\_of\_nonneg}), and double-sum interchange (\texttt{finSum\_comm}).

On $\mathrm{Vec}(n)$, we define zero, all-ones, addition, negation, subtraction, scalar multiplication, standard basis vectors $e_j$ (\texttt{vbasis}), head-tail constructors (\texttt{vcons}, \texttt{vtail}), block concatenation and splitting (\texttt{vconcat}, \texttt{vsplitL}, \texttt{vsplitR}), pointwise ordering (\texttt{vle}, \texttt{vnonneg}), and the inner product $\langle u, v \rangle := \sum_i u_i v_i$ (\texttt{dot}). For finite linear combinations $\mathrm{linComb}(c, v)_j := \sum_i c_i v_{i,j}$, we prove inner-product linearity:
\[
\langle u, \mathrm{linComb}(c, v) \rangle = \sum_{i \in \mathrm{Fin}\,m} c_i \langle u, v_i \rangle \qquad (\texttt{dot\_linComb\_right}).
\]

For matrices, we define transpose $A^T$, negation $-A$, identity $I_n$, horizontal concatenation $[A \mid B]$ (\texttt{matHConcat}), vertical stacking (\texttt{matVStack}), right product $(Ax)_i := \langle A_i, x \rangle$ (\texttt{mulVec}), and left product $(y^T A)_j := \langle y, A_{\cdot, j} \rangle$ (\texttt{vecMul}), together with the block-product laws and the fundamental adjoint identity:
\begin{lemma}[Adjoint Identity]
For all $A \in \mathrm{Mat}(m, n)$, $y \in \mathrm{Vec}(m)$, and $x \in \mathrm{Vec}(n)$,
\[
\langle y, A x \rangle = \langle y^T A, x \rangle \qquad (\texttt{dot\_mulVec\_eq\_vecMul\_dot}).
\]
\end{lemma}

\section{Fourier--Motzkin Elimination}

A linear inequality $r \le \langle a, x \rangle$ in $n$ rational variables is stored as a record \texttt{LinIneq n} with fields \texttt{coeff} and \texttt{rhs}, and satisfaction predicate \texttt{LinIneq.sat}. We define the nonnegative conic hull \texttt{InCone S} inductively as the smallest set containing $S$ and $\langle 0, x \rangle \ge 0$ and closed under addition and nonnegative rational scaling.

\begin{lemma}[Conic Certificate Equivalence]
For every finite list $S$ of linear inequalities in $n$ variables and every inequality $c$, $c \in \mathrm{InCone}(S)$ if and only if there exists a nonnegative weight vector $w \in \mathrm{Vec}(|S|)$ with $\sum_i w_i S_i.\mathrm{coeff} = c.\mathrm{coeff}$ and $\sum_i w_i S_i.\mathrm{rhs} = c.\mathrm{rhs}$ (\texttt{inCone\_iff\_exists\_weights}).
\end{lemma}

Given a system $S$ in $n + 1$ variables, one step of Fourier--Motzkin elimination (\texttt{fmStep S}) partitions $S$ by the sign of the leading coefficient $c_0$: zero-coefficient constraints are retained after dropping coordinate~$0$, while every pair $(p, q)$ with $p_0 > 0$ and $q_0 < 0$ is combined as $p_0^{-1} p + (-q_0)^{-1} q$ (\texttt{fmCombine}). We verify both:
\begin{enumerate}
\item \emph{Certificate preservation} (\texttt{fmStep\_inCone}, \texttt{fmStep\_lift\_inCone}): lifting any element of $\mathrm{InCone}(\mathrm{fmStep}(S))$ back to $n + 1$ variables with leading coefficient~$0$ yields an element of $\mathrm{InCone}(S)$.
\item \emph{Solution extension} (\texttt{fmStep\_extend\_sol}): any solution $x' \in \mathbb{Q}^n$ of $\mathrm{fmStep}(S)$ satisfies every implied lower bound $\le$ every implied upper bound on $x_0$, so choosing the maximum lower bound (or minimum upper bound if no lower bounds exist, or $0$ if both lists are empty) yields $x_0 \in \mathbb{Q}$ such that $(x_0, x')$ solves $S$.
\end{enumerate}

Induction on $n$ (with base case $n = 0$ splitting on whether every right-hand side is $\le 0$) produces the complete elimination theorem:

\begin{theorem}[Fourier--Motzkin Elimination]
For every $n \in \mathbb{N}$ and finite list $S$ of linear inequalities in $\mathbb{Q}^n$, either there exists $x \in \mathbb{Q}^n$ satisfying all inequalities in $S$, or there exists $r > 0$ such that $(0, r) \in \mathrm{InCone}(S)$ (\texttt{fourier\_motzkin}). In particular, $S$ is satisfiable if and only if no such strictly positive contradiction lies in $\mathrm{InCone}(S)$ (\texttt{fourier\_motzkin\_iff}).
\end{theorem}

Representing a matrix inequality $b \le Ax$ as a list of $m$ constraints (\texttt{matIneqList}) and converting the conic certificate via \texttt{inCone\_iff\_exists\_weights} immediately gives the master theorem of the alternative:

\begin{corollary}[Master Matrix Alternative]
For all $A \in \mathrm{Mat}(m, n)$ and $b \in \mathrm{Vec}(m)$, either $\exists x \in \mathbb{Q}^n,\, b \le Ax$, or $\exists u \in \mathbb{Q}^m,\, u \ge 0 \;\land\; u^T A = 0 \;\land\; 0 < \langle u, b \rangle$ (\texttt{farkas\_raw}).
\end{corollary}

\section{Farkas' Lemma and Theorems of the Alternative}

By vertically stacking constraint blocks (\texttt{matVStack}) and applying \texttt{farkas\_raw}, we prove all three classical forms of Farkas' lemma together with mutual exclusivity and exact iff characterizations:

\begin{theorem}[Farkas' Lemma, Three Forms]
For all $A \in \mathrm{Mat}(m, n)$ and $b \in \mathrm{Vec}(m)$:
\begin{enumerate}
\item \textbf{Standard Equality Form} (\texttt{farkas\_lemma}, \texttt{farkas\_exclusive}, \texttt{farkas\_iff}): Exactly one of the following holds:
\[
\exists x \in \mathbb{Q}^n,\; x \ge 0 \;\land\; Ax = b
\qquad\text{or}\qquad
\exists y \in \mathbb{Q}^m,\; y^T A \ge 0 \;\land\; \langle y, b \rangle < 0.
\]
\item \textbf{Nonnegative Inequality Form} (\texttt{farkas\_ineq}, \texttt{farkas\_ineq\_exclusive}, \texttt{farkas\_ineq\_iff}): Exactly one of the following holds:
\[
\exists x \in \mathbb{Q}^n,\; x \ge 0 \;\land\; Ax \le b
\qquad\text{or}\qquad
\exists y \in \mathbb{Q}^m,\; y \ge 0 \;\land\; y^T A \ge 0 \;\land\; \langle y, b \rangle < 0.
\]
\item \textbf{Sign-Unrestricted Inequality Form} (\texttt{farkas\_le}, \texttt{farkas\_le\_iff}):
\[
(\exists x \in \mathbb{Q}^n,\; Ax \le b)
\iff
\neg(\exists y \in \mathbb{Q}^m,\; y \ge 0 \;\land\; y^T A = 0 \;\land\; \langle y, b \rangle < 0).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), stack $A$, $-A$, and $I_n$ with right-hand side $(b, -b, 0)$. A dual certificate $(u_1, u_2, w) \ge 0$ satisfies $u_1^T A - u_2^T A + w^T = 0$ and $\langle u_1 - u_2, b \rangle > 0$; setting $y = u_2 - u_1$ yields $y^T A = w^T \ge 0$ and $\langle y, b \rangle < 0$. Exclusivity follows from $0 \le \langle y^T A, x \rangle = \langle y, Ax \rangle = \langle y, b \rangle < 0$. Parts~(2) and~(3) follow analogously by stacking $[-A; I_n]$ and $[-A]$ respectively.
\end{proof}

\section{Linear Programming Duality and Complementary Slackness}

We formalize both major standard forms of linear programming over $\mathbb{Q}$.

\subsection{Standard Inequality Form}
For $A \in \mathrm{Mat}(m, n)$, $b \in \mathrm{Vec}(m)$, and $c \in \mathrm{Vec}(n)$, define the primal--dual pair:
\begin{align*}
\text{(P)} &\quad \max\; \langle c, x \rangle \quad\text{s.t.}\quad Ax \le b,\; x \ge 0 & (\texttt{PrimalFeas}, \texttt{PrimalOpt}), \\
\text{(D)} &\quad \min\; \langle b, y \rangle \quad\text{s.t.}\quad y^T A \ge c,\; y \ge 0 & (\texttt{DualFeas}, \texttt{DualOpt}).
\end{align*}

\begin{theorem}[LP Duality and Complementary Slackness, Inequality Form]
\leavevmode
\begin{enumerate}
\item \textbf{Weak Duality} (\texttt{lp\_weak\_duality}): If $x$ is primal-feasible and $y$ is dual-feasible, then $\langle c, x \rangle \le \langle b, y \rangle$.
\item \textbf{Strong Duality (Both Feasible)} (\texttt{lp\_strong\_duality}): If both (P) and (D) are feasible, then there exist $x^*$ primal-optimal and $y^*$ dual-optimal with $\langle c, x^* \rangle = \langle b, y^* \rangle$.
\item \textbf{Strong Duality (Primal Bounded)} (\texttt{lp\_strong\_duality\_of\_primal\_bounded}): If (P) is feasible and bounded above, then (D) is feasible (\texttt{lp\_dual\_feas\_of\_primal\_bounded}) and both (P) and (D) attain optimal solutions with equal objective values.
\item \textbf{Unboundedness} (\texttt{lp\_primal\_unbounded\_of\_dual\_infeasible}): If (P) is feasible and (D) is infeasible, then for every $M \in \mathbb{Q}$ there exists a primal-feasible $x$ with $M < \langle c, x \rangle$.
\item \textbf{Complementary Slackness} (\texttt{lp\_complementary\_slackness}): For primal-feasible $x$ and dual-feasible $y$, $(x, y)$ is an optimal pair with equal values if and only if
\[
\forall j \in \mathrm{Fin}\,n,\; x_j\bigl((y^T A)_j - c_j\bigr) = 0
\quad\text{and}\quad
\forall i \in \mathrm{Fin}\,m,\; y_i\bigl(b_i - (Ax)_i\bigr) = 0.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) is the chain $\langle c, x \rangle \le \langle y^T A, x \rangle = \langle y, Ax \rangle \le \langle y, b \rangle = \langle b, y \rangle$. For~(2), apply \texttt{farkas\_raw} to the combined $(n + m)$-variable system enforcing $Ax \le b$, $x \ge 0$, $y^T A \ge c$, $y \ge 0$, and $\langle c, x \rangle - \langle b, y \rangle \ge 0$. Any solution $(x^*, y^*)$ achieves equality by weak duality and is therefore jointly optimal. A dual certificate $(u_1, u_2, u_3, u_4, t) \ge 0$ satisfies $u_1^T A \ge t c$, $A u_3 \le t b$, and $\langle u_1, b \rangle < \langle u_3, c \rangle$. If $t = 0$, feasibility of $(x_0, y_0)$ yields $\langle c, u_3 \rangle \le 0 \le \langle b, u_1 \rangle$, a contradiction; if $t > 0$, scaling $(t^{-1} u_3, t^{-1} u_1)$ violates weak duality. Part~(3) applies \texttt{farkas\_ineq} to the infeasible system $Ax \le b, x \ge 0, \langle c, x \rangle \ge M + 1$ to extract a dual-feasible point and invokes~(2). Part~(4) is the contrapositive. Part~(5) follows from the exact duality-gap identity
\[
\langle x, y^T A - c \rangle + \langle y, b - Ax \rangle = \langle b, y \rangle - \langle c, x \rangle
\]
and \texttt{dot\_eq\_zero\_iff\_of\_nonneg}.
\end{proof}

\subsection{Standard Equality Form}
For the equality-form pair
\begin{align*}
\text{(P\textsubscript{eq})} &\quad \min\; \langle c, x \rangle \quad\text{s.t.}\quad Ax = b,\; x \ge 0 & (\texttt{PrimalEqFeas}, \texttt{PrimalEqOpt}), \\
\text{(D\textsubscript{eq})} &\quad \max\; \langle b, y \rangle \quad\text{s.t.}\quad y^T A \le c & (\texttt{DualEqFeas}, \texttt{DualEqOpt}),
\end{align*}
the same combined-system methodology yields weak duality $\langle b, y \rangle \le \langle c, x \rangle$ (\texttt{lpEq\_weak\_duality}), strong duality when both are feasible (\texttt{lpEq\_strong\_duality}), and exact complementary slackness $\forall j,\; x_j (c_j - (y^T A)_j) = 0$ (\texttt{lpEq\_complementary\_slackness}).

\section{von Neumann's Minimax Theorem}

Define the rational probability simplex $\Delta_k := \{ p \in \mathrm{Vec}(k) \mid p \ge 0 \;\land\; \sum_i p_i = 1 \}$ (\texttt{IsSimplex}). Standard basis vectors belong to $\Delta_k$ (\texttt{basis\_isSimplex}). A rational number $v \in \mathbb{Q}$ is a \emph{game value} of $A \in \mathrm{Mat}(m, n)$ (\texttt{IsGameValue A v}) if there exist $x \in \Delta_m$ with $v \le (x^T A)_j$ for all $j$ and $y \in \Delta_n$ with $(Ay)_i \le v$ for all $i$.

\begin{lemma}[Weak Minimax and Value Uniqueness]
For any $x \in \Delta_m$, $y \in \Delta_n$, if $\forall j, v \le (x^T A)_j$ and $\forall i, (Ay)_i \le w$, then $v \le \langle x, Ay \rangle \le w$ (\texttt{minimax\_weak}). Consequently, if a matrix game has a game value, it is unique (\texttt{game\_value\_unique}).
\end{lemma}

\begin{theorem}[von Neumann's Minimax Theorem]
Let $A \in \mathrm{Mat}(m, n)$ with $m > 0$ and $n > 0$. There exist mixed strategies $x^* \in \Delta_m$, $y^* \in \Delta_n$ and a unique value $v^* \in \mathbb{Q}$ such that:
\begin{enumerate}
\item $\forall j \in \mathrm{Fin}\,n,\; v^* \le (x^{*T} A)_j$ and $\forall i \in \mathrm{Fin}\,m,\; (A y^*)_i \le v^*$;
\item $\langle x^*, A y^* \rangle = v^*$;
\item $\forall x' \in \Delta_m,\; \langle x', A y^* \rangle \le \langle x^*, A y^* \rangle$ and $\forall y' \in \Delta_n,\; \langle x^*, A y^* \rangle \le \langle x^*, A y' \rangle$ (\texttt{von\_neumann\_minimax}).
\end{enumerate}
In particular, $v^*$ equals both the maximum guaranteed row payoff and the minimum guaranteed column loss (\texttt{minimax\_maximin\_eq}).
\end{theorem}
\begin{proof}
Set $M := 1 + \sum_{i,j} |A_{i,j}|$ and $B_{i,j} := A_{i,j} + M$. Every entry satisfies $B_{i,j} \ge 1$. Consider the inequality-form LP pair $\max \langle \mathbf{1}, p \rangle$ s.t. $Bp \le \mathbf{1}, p \ge 0$ and $\min \langle \mathbf{1}, q \rangle$ s.t. $q^T B \ge \mathbf{1}, q \ge 0$. The primal is feasible at $p = 0$, and the dual is feasible at $q = e_0$ since $B_{0,j} \ge 1$. By \texttt{lp\_strong\_duality}, there exist optimal $p^*, q^*$ with common value $s := \langle \mathbf{1}, p^* \rangle = \langle \mathbf{1}, q^* \rangle$. Since $q^{*T} B \ge \mathbf{1}$ and $n > 0$, we cannot have $q^* = 0$, so $s > 0$. Setting $x^* = s^{-1} q^* \in \Delta_m$, $y^* = s^{-1} p^* \in \Delta_n$, and $v^* = s^{-1} - M$ yields $(x^{*T} A)_j = (x^{*T} B)_j - M \ge s^{-1} - M = v^*$ and $(A y^*)_i = (B y^*)_i - M \le s^{-1} - M = v^*$. Weak minimax and antisymmetry give $\langle x^*, A y^* \rangle = v^*$ and the Nash saddle-point inequalities.
\end{proof}

\begin{corollary}[Skew-Symmetric Games]
If $n > 0$ and $A \in \mathrm{Mat}(n, n)$ satisfies $A^T = -A$, then $A$ has exact game value $0$ (\texttt{skew\_symmetric\_game\_value\_zero}).
\end{corollary}
\begin{proof}
If $(x, y, v)$ is a saddle point for $A$, then skew-symmetry turns $v \le x^T A$ and $Ay \le v$ into $Ax \le -v$ and $-v \le y^T A$, showing that $-v$ is also a game value. By \texttt{game\_value\_unique}, $v = -v$, hence $(1 + 1) v = 0$, and since $1 + 1 > 0$ in $\mathbb{Q}$, $v = 0$.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{LPDualityFarkas.lean} (2{,}926 lines, 135{,}701 bytes) were verified by Lean~4.37.1 on 2026-12-26T14:17:15Z with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 35 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 34 depend on \texttt{[propext, Classical.choice, Quot.sound]} and \texttt{Q.le\_trans} depends on \texttt{[propext, Classical.choice]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ll@{}}
\toprule
Lean Declaration (namespace \texttt{LPDualityFarkas}) & Verified Axioms \\
\midrule
\texttt{Q.ext\_of\_cross} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{Q.add\_assoc} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{Q.mul\_assoc} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{Q.left\_distrib} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{Q.mul\_inv\_cancel} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{Q.le\_trans} & \texttt{propext, Classical.choice} \\
\texttt{Q.mul\_le\_mul\_of\_nonneg\_left} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{finSum\_comm} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dot\_linComb\_right} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dot\_mulVec\_eq\_vecMul\_dot} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{inCone\_iff\_exists\_weights} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fourier\_motzkin} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fourier\_motzkin\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{farkas\_raw} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{farkas\_ineq} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{farkas\_ineq\_exclusive} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{farkas\_ineq\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{farkas\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{farkas\_exclusive} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{farkas\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{farkas\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{farkas\_le\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lp\_weak\_duality} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lp\_strong\_duality} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lp\_strong\_duality\_of\_primal\_bounded} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lp\_primal\_unbounded\_of\_dual\_infeasible} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lp\_complementary\_slackness} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lpEq\_weak\_duality} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lpEq\_strong\_duality} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lpEq\_complementary\_slackness} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{minimax\_weak} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{game\_value\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{von\_neumann\_minimax} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{minimax\_maximin\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{skew\_symmetric\_game\_value\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 35 audited declarations in \texttt{LPDualityFarkas.lean} (verbatim transcript in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed for the manuscript.

\end{document}